\documentclass[11pt]{article}
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}

\newcommand{\N}{\mathcal N}

\newcommand{\go}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\prooflink}[1]{\hyperref[#1]{proof}}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\dd}{\,d}
\newcommand{\sech}{\operatorname{sech}}
\title{The polynomial degree of Gaussian estimation\\with growing signal diameter}
\author{Eren Ercan\\[-2pt]\small\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{}
\hypersetup{pdftitle={The polynomial degree of Gaussian estimation with growing signal diameter}}
\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
For a Gaussian observation with identity covariance, suppose the possible means have diameter at most $D$ and the targets have norm at most one. At fixed accuracy the worst degree needed to attain unrestricted squared risk within that accuracy has order $D^2\log^2 D$ as $D\to\infty$. Below any fixed multiple smaller than $1/(8\pi^2)$ of this scale the worst excess risk tends to one. Above a large constant times it the excess tends to zero. Both statements apply to minimax and Bayes risk in arbitrary dimensions. Scalar targets and a uniform prior on a single orbit suffice for the lower bounds.

When $\sqrt n/(D\log(2+D))\to\infty$ and $D\ge2$, the logarithm of the largest excess risk at degree $n$ is asymptotic to $-2\pi\sqrt n/D$. For shrinking diameters we give the leading logarithm at every scale. When one of many readings is shifted, a calculation indexed by integer partitions gives the full polynomial estimator.
\end{abstract}
\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{\vskip1pt\noindent\def\numberline##1{\makebox[1.8em][l]{##1}}\textbf{#1}\nobreak\leaders\hbox to .72em{\hss.\hss}\hfill\nobreak\makebox[1.6em][r]{#2}\par}
\makeatother
\tableofcontents
\endgroup
\vspace{-.6em}\section*{Results}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\
\midrule
Growing diameter & Degree threshold and sharp exponent & \go{th:main}, \prooflink{pr:main}\\[3pt]
Accuracy $\delta$ & Joint degree bounds in $D$ and $\delta$ & \go{th:acc}, \prooflink{pr:acc}\\[3pt]
Translations & A common filter at growing radius & \go{th:trans}, \prooflink{pr:trans}\\[3pt]
One shifted entry & Maximal loss for a scalar target & \go{th:small}, \prooflink{pr:small}\\[3pt]
Balanced labels & The cost of rare ties & \go{th:pairs}, \prooflink{pr:pairs}\\[3pt]
Small diameter & The joint asymptotic at all strengths & \go{th:weak}, \prooflink{pr:weak}\\[3pt]
One shifted entry & Minimax fit by integer partitions & \go{th:orbit}, \prooflink{pr:orbit}\\
\bottomrule
\end{tabularx}
\normalsize
\clearpage
\section{How much can a degree restriction cost?}\label{sec:first}

Consider a list of instruments whose readings have independent standard Gaussian errors. One reading has a positive mean shift $a$. The question is which half of the list contains it. When the number of instruments is just below $\exp(a^2/2)$, taking the largest reading can give vanishing error. We will see that a polynomial can still have nearly the error of guessing, even at degrees much larger than $a^2$.

More generally observe $Y=x+Z$ with $Z$ standard Gaussian in $\R^d$. A nonempty set $K$ consists of possible pairs $(x,t)$ with $t\in\R^p$ the quantity to be estimated. The loss is squared Euclidean error. Assume $\diam\{x:(x,t)\in K\}\le D$ and $\|t\|\le1$. Common positive definite noise covariance can be reduced to this case by whitening. For a prior on the pairs write $B$ for the unrestricted Bayes risk and $B_n$ for the minimum over polynomials of total degree at most $n$. Write $C,C_n$ for the analogous minimax risks over $K$, taking infima. Define
\[
        P_n(D)=\sup_\mu(B_n-B),\qquad A_n(D)=\sup_K(C_n-C).
\]
The suprema include all finite dimensions. Let $E_n(D)$ denote either quantity. Logarithms are natural.

\begin{maintheorem}\label{th:main}
For every fixed $0<c<1/(8\pi^2)$ and a sufficiently large absolute $C_0$, as $D\to\infty$,
\begin{align*}
          n\le cD^2\log^2 D &\quad\Longrightarrow\quad E_n(D)\to1,\\
          n\ge C_0D^2\log^2 D &\quad\Longrightarrow\quad E_n(D)\to0 .
\end{align*}
For $D\ge2$ possibly varying with $n$,
\begin{equation}\label{eq:large}
   \frac{\sqrt n}{D\log(2+D)}\to\infty
       \quad\Longrightarrow\quad
   \log E_n(D)\sim-2\pi\sqrt n/D.
\end{equation}
The same conclusions hold with scalar targets alone, or allowing separable Hilbert spaces of means and targets in Gaussian white noise.
\end{maintheorem}

\begin{maintheorem}\label{th:acc}
Let $n_\delta(D)$ be the least degree with $E_n(D)\le\delta$. Uniformly for $D\ge2$ and $0<\delta\le1/10$,
\[
     n_\delta(D)\asymp D^2\big(\log(2+D)+\log(1/\delta)\big)^2 .
\]
If $\log(1/\delta)/\log(2+D)\to\infty$, then
$n_\delta(D)\sim D^2\log^2(1/\delta)/(4\pi^2)$.
\end{maintheorem}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\fill[PaleBlue,rounded corners=3pt] (0,0) rectangle (7.6,6.1);
\fill[PaleTeal,rounded corners=3pt] (7.8,0) rectangle (15.56,6.1);
\node[anchor=west,font=\bfseries\small,text=Ink] at (.16,5.68) {A constraint from every scale};
\node[anchor=west,font=\bfseries\small,text=Ink] at (7.95,5.68) {Two plausible signals};
\begin{scope}[shift={(5.73,2.7)},x=.88cm,y=1cm]
\draw[Ink,->] (-5.91,0)--(1.42,0) node[right] {$t$};
\draw[Ink,->] (0,-1.29)--(0,2.22);
\fill[Blue!18] (-5.5,0)--(-5.5,-1.23)--(-.75,0)--cycle;
\draw[Rust,very thick] (-5.5,-1.23)--(-.75,0)--(1.23,0);
\foreach \xx in {1.35,2.4,4.36}{
 \draw[Blue,dashed] (-\xx,{-.259*(\xx-.75)})--(-\xx,0);
 \draw[Blue,->] (-\xx,0)--(-.03,1.33);}
\fill[Ink] (0,1.33) circle (2pt);
\node[right] at (0,1.33) {$i$};
\node[text=Blue] at (-3.79,1.75) {$\displaystyle\int_b^a\frac{a t}{1+t^2}\dd t$};
\node[below] at (-.75,-.02) {$-b$};
\node[below] at (-5.5,-1.2) {$-a$};
\node[text=Rust] at (-2.78,-1.16) {$-\tfrac a2(|t|-b)$};
\end{scope}
\node at (3.8,.49) {The loss in log size is of order $a\log a$.};
\begin{scope}[shift={(8.64,1.39)},x=1.22cm,y=.91cm]
\draw[Ink,->] (0,0)--(4.62,0) node[right] {$Y_i$};
\draw[Ink,->] (0,0)--(0,4.18) node[right] {$Y_j$};
\fill[Teal!15] (0,3.91)--(3.91,0)--(4.24,0)--(.1,4.14)--(0,4.14)--cycle;
\draw[Teal,very thick] (0,4.07)--(4.07,0);
\draw[Blue,densely dashed] (0,0)--(3.62,3.62);
\foreach \x/\y in {0/1.89,1.89/0}{
 \draw[Blue] (\x,\y) circle [radius=.45];
 \fill[Blue] (\x,\y) circle (2pt);}
\fill[Rust] (2.035,2.035) circle (2.6pt);
\draw[->,Rust,thick] (2.09,1.98)--(2.96,1.11) node[above right] {$t$};
\node[above] at (2.035,2.85) {tie};
\draw[->,Ink] (2.035,2.82)--(2.035,2.16);
\node[text=Teal] at (3.54,3.69) {$s$ fixed};
\node[below] at (1.89,-.36) {$a$};
\node[left] at (-.35,1.89) {$a$};
\end{scope}
\node at (11.68,.49) {The contrast has a pole near $i\pi/D$.};
\end{tikzpicture}
\caption{Left, after centring the active reading at $a$, the two Gaussian norm constraints depress the logarithm of a polynomial on the negative half-line. The Poisson kernel at $i$ gives a comparable contribution on each geometric interval. Right, fixing the sum of two readings leaves a contrast along the green line. A rare high sum reveals the binary singularity. There are enough distinct pairs to recover its contribution in squared risk.}\label{fig:mechanism}
\end{figure}

\paragraph{Two different obstructions.}
For a fixed diameter, a binary problem forces the exponent in \eqref{eq:large}. Its probability of observing an ambiguous signal can be as small as $\exp(-D^2/8)$ when $D$ grows. For \eqref{eq:large} we instead use many pairs and extract their contributions in orthogonal subspaces. For the transition itself we use a constraint on a single variable under two Gaussian laws, as illustrated in Figure~\ref{fig:mechanism}.

\paragraph{Related work.}
Schramm and Wein \cite{sw} and Sohn and Wein \cite{sohn} study the estimating power of low-degree polynomials for planted models. Carpentier et al.\ \cite{cg} construct almost orthonormal bases for lower bounds under dependent observations. Here the extremum ranges over all Gaussian shifts and bounded targets at a prescribed diameter. In our lower examples a maximum and a lookup of a sign suffice above the statistical threshold. The degree lower bound therefore concerns polynomial approximation as a real-valued estimator. It places no comparable restriction on running time or on applying a discontinuous decision after polynomial evaluation.

\section{One polynomial under all translations}\label{sec:trans}

Write $\gamma_s=\N(s,I)$ and $\gamma=\gamma_0$. Let $\Pi_j$ be the homogeneous Hermite projection of degree $j$ under $\gamma$. A sharp cutoff can amplify the top coefficients under translation. We will spread its differences over intervals whose lengths decrease in harmonic progression.

\begin{maintheorem}\label{th:trans}
There are absolute constants $C_1,C_2$ with the following property. Let $D\ge2$ and $n$ be an integer with
\[
              m=\lceil C_1 D\sqrt n\log(2+n)\rceil\le n-1 .
\]
There are weights $0\le\chi_j\le1$, equal to one for $0\le j\le n-m$ and zero above $n$, such that $P f=\sum\chi_j\Pi_j f$ satisfies
\[
  \|f-P f\|_{L^2(\gamma_s)}\le C_2
         \inf_{\deg p\le n-m}\|f-p\|_{L^2(\gamma_s)},\qquad \|s\|\le D.
\]
This holds for vector functions square integrable under both laws.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:trans}
Let $J=\lceil A D\sqrt n\rceil$ with a large absolute $A$. Choose $C_1$ sufficiently large that $J\le m$. Put $H_J=\sum_{i=1}^J 1/i$ and let $U_i$ be independent uniforms on the integers from zero through $\lfloor m/(H_J i)\rfloor$. Use
\[
             \chi_j=\Prob\{n-m+\textstyle\sum_i U_i\ge j\}.
\]
For $k\le J$ apply each of $k$ successive forward differences to a different one of the first $k$ uniform masses in the convolution. Each differenced mass has total variation norm twice its largest entry. Thus
\[
                  |\Delta^k\chi_j|\le (2 H_J/m)^k k!.
\]
For larger $k$ use $2^k$.

For polynomials let $T_s f(y)=f(y+s)$. The block of $T_s P T_{-s}$ from Hermite degree $j+k$ to degree $j$ is
\[
                  \frac{\Delta^k\chi_j}{k!}\,\partial_s^k .
\]
Indeed expand both translations as exponentials of the directional derivative, which lowers degree by one. The derivative has block norm at most $D^k\sqrt{(j+k)!/j!}$, by rotating onto one axis and differentiating normalized Hermites. We need only $j\le n$. For $1\le k\le J$ the resulting bound is $(2H_JD\sqrt{2n}/m)^k\le 2^{-k}$. For $J<k\le n$ it is $(2eD\sqrt{2n}/k)^k$, and for $k>n$ it is $(2eD\sqrt{2/k})^k$. Both are at most $2^{-k}$ by the choices of $A,C_1$.

At fixed $k$ the blocks have orthogonal inputs and outputs. Summing over $k$ gives norm at most two. Polynomials are dense under $\gamma+\gamma_s$, since the Laplace transform of a function orthogonal to all polynomials against this measure is entire with zero Taylor series. Therefore the same estimate holds on the intersection of the spaces. Subtracting a polynomial fixed by $P$ proves the result with $C_2=3$.
\end{proof}

\section{A uniform upper bound}\label{sec:upper}

Write $f(y)=\E[t\mid Y=y]$ for the continuous posterior mean under a given prior. The sharp constant comes from the following derivative bound. We give the argument since a dimension factor in it would affect the transition.

\begin{lemma}\label{lem:der}
For $0<b<\pi$ there is $M_b<\infty$ independent of $D$, the dimensions and the prior such that
\[
           \sup_y\|D^k f(y)\|_{\rm HS}\le M_b k!(D/b)^k .
\]
\end{lemma}

\begin{proof}
At a fixed observation take the posterior distribution, translate the means, and divide them by $D$ to obtain a random vector $X$ of norm and diameter at most one. Then
\[
             f(y+z/D)=\frac{\E[t\exp(X\cdot z)]}{\E[\exp(X\cdot z)]}.
\]
Use a complex bilinear dot product. Fix $b<b'<\pi$. A common rotation of the complex terms bounds the denominator below in modulus by $c=e^{-b'}\cos(b'/2)$ on $\|z\|\le b'$, since the phases occupy an interval of length at most $b'$.

Split $X=(U,V)$ into the eigenvectors of $\E XX^\top$ with eigenvalues above $\eta^2$ and the remaining directions. The first dimension $q$ is at most $\eta^{-2}$. For an independent copy $V'$,
$\E(V\cdot V')^2\le\eta^2$. For $\|z\|\le b'$ in the first space, the coefficient of degree $j\ge1$ in the second space in the numerator satisfies
\[
       \|\E[t e^{U\cdot z}V^{\otimes j}]/j!\|_{\rm HS}
                     \le e^{b'}\sqrt\eta/j!.
\]
This follows by squaring and using $\E|V\cdot V'|^j\le\eta$. It holds for the denominator as well. The series norm given by the sum of tensor norms weighted by $(b')^j$ is submultiplicative for scalar products of series, since symmetrization is contractive. Choose $\eta$ depending only on $b'$ so that the denominator tail has norm less than $c/2$. A geometric series bounds the quotient coefficient of degree $j$ by $C_{b'}(b')^{-j}$ uniformly in the first ball.

By Cauchy's formula the homogeneous part of degree $i$ in the first variables is bounded by $C_{b'}(b')^{-i-j}$ on their complex unit sphere. Its tensor norm costs a factor $\binom{q+i-1}{i}^{1/2}$ when $q>0$. Indeed average its squared norm against a complex standard Gaussian. The moment is $i!$ times the tensor norm squared by the monomial integral, while the radial moment is $q(q+1)\cdots(q+i-1)$. For $q=0$ only $i=0$ occurs. Extend each mixed tensor by zero and symmetrize. The polynomial loss in $k=i+j$ is absorbed by replacing $b'$ with $b$.
\end{proof}

Let $L=n-m$ in Theorem~\ref{th:trans}. The orthogonal Hermite expansion of $f$ under $\gamma_s$ has squared coefficient norms $w_{j,s}$. Differentiation of normalized Hermites and integration by parts give
\[
     \sum_{j\ge k}j(j-1)\cdots(j-k+1)w_{j,s}
          =\int\|D^k f\|_{\rm HS}^2\dd\gamma_s.
\]
Each ordered derivative counts the corresponding ordered choices among the $j$ slots. The lemma justifies integration by parts. Taking $k=\lfloor b\sqrt L/D\rfloor$ when this is positive gives
\begin{equation}\label{eq:local}
 \left(\sum_{j>L}w_{j,s}\right)^{1/2}
 \le \frac{M_b k!(D/b)^k}{(L+1-k)^{k/2}}
 \le C_b(1+\sqrt L/D)^{1/2}e^{-b\sqrt L/D}.
\end{equation}
Here Stirling's formula costs $O(k^2/L)=O_b(1)$ in the exponent beyond the square root prefactor. Bounded $L$ or zero $k$ can be included by changing $C_b$.

Use the same filtered polynomial under every $\gamma_s$, after translating the means into the ball of radius $D$. Integrating over the prior, orthogonality to the posterior residual bounds $B_n-B$ by nine times the square of the last expression in \eqref{eq:local}. In particular if $n\ge C_0D^2\log^2 D$ for sufficiently large $C_0$ then $L\ge n/2$. If $\sqrt n/(D\log(2+D))\to\infty$, then $m/n\to0$ because $\log n=2\log D+2\log(\sqrt n/D)$. Letting $b\uparrow\pi$ gives the upper exponent in \eqref{eq:large}.

\paragraph{Minimax risk and infinite dimensions.}
For a finite list polynomial minimax equals maximal polynomial Bayes risk by convex minimax on the probability simplex. The full risk dominates every full Bayes risk. Hence $A_n\le P_n$ first for finite lists and then for general sets by finite intersection. In detail, polynomial risk sublevel sets are weakly closed and any single alternative bounds the coefficient norm by the inverse translation bound $\|T_{-s}\|\le e^{D\sqrt n}$ on degrees through $n$. Intersect inside that weakly compact ball.

For Gaussian white noise take the closure of the finite coordinate polynomials in the reference Gaussian $L^2$ at each degree. The translation bound follows by exponentiating the Hermite derivative and carries over to this closure. A finite list needs only the spans of its means and targets, by conditional averaging of orthogonal noise. For general priors on separable Hilbert spaces take finite quantizations in mean distance in both coordinates. Unrestricted Bayes risks converge by clipping to the unit ball and the total variation bound for Gaussian shifts by a constant times mean distance. For polynomials, translation on this closure is Lipschitz as an operator on bounded sets of shifts by integrating the directional derivative. Any rule of average risk at most two has reference norm at most $(1+\sqrt2)e^{D\sqrt n}$ by the inverse bound. Thus the polynomial risks converge uniformly on the needed ball for each fixed degree. This proves the same upper bounds in that setting.

\section{A single shifted coordinate}\label{sec:small}

Let $\phi$ denote the standard normal density. We first give a polynomial estimate in one variable. It exploits the whole interval between two scales. Keeping only the most restrictive point would lose the logarithm.

\begin{lemma}\label{lem:cusp}
Put $b=\log a$ and let $a\to\infty$. Suppose $P$ has degree at most $n$ and
\[
   \int P(t)^2\phi(t)\dd t\le a^4,\qquad
   \int P(t)^2\phi(t)e^{-at}\dd t\le a^4 e^{ab}.
\]
For any fixed $0<c_0<1/(4\pi^2)$, if $n\le c_0 a^2\log^2 a$ then $P$ tends uniformly to zero on every fixed bounded interval, uniformly over these polynomials.
\end{lemma}

\begin{proof}
We can take the largest allowed $n$. On the upper half-plane
the first constraint gives
\[
          \log|P(x+iy)|\le C\log a+x^2/4+y\sqrt n .
\]
Indeed expand in the normalized probabilists' Hermites
$H_j/\sqrt{j!}$. On $|w|=\sqrt j$ the generating function
$\exp((x+iy)w-w^2/2)$ has modulus at most
$\exp(j/2+x^2/4+y\sqrt j)$ by completing the square in
$\Re w$. Apply Cauchy's formula and Stirling, then sum over
$j$ using the coefficient bound $a^2$. The coefficient one
on $y\sqrt n$ will matter.

On $-a/2\le t\le-2b$ the second constraint improves the real
bound, after increasing $C$, by at least
\[
 q(t)=\left(\tfrac a2(|t|-b)-\log_+ F(t)\right)_+,\qquad
 F(t)=a^{-2}|P(t)|\sqrt{\phi(t)}e^{-a(t+b)/2}.
\]
Indeed $\int F^2\le1$, and the defining identity gives the
bound whenever $q(t)>0$. Extend $q$ by zero. Its half-plane
Poisson integral $U$ is at most $C'ay$ on the upper semicircle
of radius $a$, since the support has distance at least $a/2$
from the arc and $\int q=O(a^3)$. Comparison on the half-disc
with a harmonic majorant now gives
\[
 \log|P(x+iy)|\le C\log a+(x^2-y^2)/4+y\sqrt n+C''ay-U(x+iy).
\]
Indeed the extra linear term covers both $y^2/4$ and $U$ on
the arc. One may first taper the deficit continuously to zero at
its endpoints and pass to the limit. For bounded $x$ and
$0<y\le1$ we have
\[
 U(x+iy)\ \ge\ \frac{y}{\pi}\int_{2b}^{a/2}
     \frac{a(t-b)/2-\log_+ F(-t)}{(t+x)^2+y^2}\,\dd t
 \ \ge\ \frac{ay}{2\pi}\big(\log(a/b)-O(1)\big).
\]
Here $\log_+F\le F^2$ and the leading integrand after removing
$a/2$ is $1/t+O((1+b)/t^2)$. Reflect the bound to the lower
half-plane. Average on the circle of radius one about a real
point of the chosen compact interval. Since the mean of $|y|$
is $2/\pi$, the submean inequality gives uniform decay for
$\sqrt{c_0}<1/(2\pi)$.
\end{proof}

\begin{maintheorem}\label{th:small}
For all large $a$ there is a scalar experiment with means $0,a e_1,\ldots,a e_N$ and targets $0,\pm1$ such that $C\to0$ and $C_n\to1$ for $n\le c_0 a^2\log^2 a$. A prior on the same list has $B_n\to1$. The null may also be
omitted. In that case the uniform prior gives $C_n=B_n\to1$ and
$C=B\to0$.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:small}
Take $N$ to be the largest even integer at most $\exp(a^2/2-a\log a)$. Half the shifts have label $+1$ and half have label $-1$, denoted by $\sigma_i$. Return zero if the maximum reading is below $a-(\log a)/2$, and otherwise return the label of the largest reading. The union bound on unshifted coordinates and the Gaussian lower tail on the shifted coordinate show $C\to0$.

Give the null mass $1/a$ and spread the remaining mass uniformly. Consider a polynomial $P$ of prior risk at most one. With $Y$ standard normal under the null define
\[
      m=\E_0 P,\qquad p_i(t)=\E_0[P\mid Y_i=a+t]-m.
\]
Under shift $i$ the conditional formula given this same reading is unchanged. Under the null the centred single-coordinate projections are orthogonal, so
\[
       \sum_i \int p_i(t)^2\phi(t+a)\dd t\le \E_0P^2\le a .
\]
Also $m^2\le a$ and the average over $i$ of $\int p_i(t)^2\phi(t)\dd t$ is $O(a)$ by the risk bound. Since $\phi(t+a)=e^{-at-a^2/2}\phi(t)$, Markov's inequality shows that both hypotheses of Lemma~\ref{lem:cusp} hold on all but an $o(1)$ fraction of the indices.

For fixed $M$ retain only good indices and $|t|\le M$. Conditional Jensen bounds the risk below by the integrated squared errors of $m+p_i(t)$ there. Since the labels remain asymptotically balanced and $p_i\to0$ uniformly there, even optimizing the common constant gives a lower limit at least $\int_{-M}^M\phi(t)\dd t$. Let $M\to\infty$. The zero rule gives the matching upper bound.

For the assertion without the null, average over permutations
preserving the labels and over interchange of the two classes
with target sign reversal. The action is transitive, so the
uniform Bayes risks equal the minimax risks. Use a symmetric
optimal polynomial $P$. Then $m=0$, all $p_i$ agree up to sign
and $\int p_i^2\phi\le4$ by conditional Jensen. We must recover
the second estimate without charging the null any mass.

Put $U_i=\exp(aY_i-a^2/2)$, $g=N^{-1}\sum U_i$ and
$S_i=g-U_i/N$ under standard noise. Set $q=\Phi(-b-1)/4$,
where $\Phi$ is the normal distribution function.
Truncating each summand in $S_i$ to $Y_j\le a-b-1$ leaves mean
at least $2q$ for the sum and bounds each term by $2e^{-a}$.
The multiplicative Chernoff bound gives
$\Pr(S_i<q)\le\exp(-cqe^a)$ with an absolute $c>0$.
Since $\log(1/q)=O(b^2)$ and $\E_0S_i^{-2}\le N^2e^{3a^2}$
by retaining one term, Cauchy--Schwarz gives
$\E_0[S_i^{-1}\mathbf1_{\{S_i<q\}}]\le N^{-3}$.

Write $H=\sum_i p_i(Y_i-a)$ and $V=\E_0 H^2$.
On $g\ge q$ use orthogonality, and on $g<q$ bound $H^2$
by $N$ times the sum of the squares, using independence of
$S_i$ from $Y_i$. Thus $\E_0(H^2/g)\le(q^{-1}+1)V$.
Since $V=\E_0(PH)$ and $\E_0(gP^2)\le4$, it follows that
$V\le4(q^{-1}+1)$. Each coordinate contributes $V/N$.
Consequently
\[
 \int p_i(t)^2\phi(t)e^{-at}\,\dd t
       =e^{a^2/2}V/N\le \exp(ab+O(b^2)).
\]
The lemma's proof applies unchanged with $2b$ in place of $b$
in the exponential constraint and the deficit, since
$\log(a/(2b))\sim\log a$. This gives the same limit by
conditional Jensen.
\end{proof}

\section{The cost of rare ties}\label{sec:pairs}

A different list gives the correct exponent at high degrees. We need to add errors from many different pairs. Conditional expectations here are first taken under independent standard noise, so the pair terms are orthogonal.

\begin{maintheorem}\label{th:pairs}
There are absolute $D_0,C,c>0$ such that for $D\ge D_0$, $h=D/2$ and $r=\sqrt n/h\ge C$, a scalar finite list with a uniform prior satisfies
\[
  C_n-C=B_n-B\ \ge\
       \frac{c}{h^2(1+r)^2}
         \exp\left\{-\pi r-C\frac{\log^2(2+r)}{h^2}\right\}.
\]
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:pairs}
Let $a=D/\sqrt2$ and let $N$ be the smallest even integer at least $e^{a^2/2}$. Use $a e_i$ with balanced labels $\sigma_i=\pm1$, omitting the null. Permutations within the halves and interchanging the two halves with simultaneous target sign change act transitively. Averaging over them preserves degree and gives the two Bayes equalities for risk. Write
\[
  U_i=e^{aY_i-a^2/2},\quad
  g=N^{-1}\sum_i U_i,\quad f=\frac{\sum_i\sigma_i U_i}{\sum_i U_i}.
\]
The Bayes excess of a polynomial $P$ is $\|f-P\|_{L^2(g\gamma)}^2$.

\paragraph{A bound for adding the pair errors.}
In $L^2(\gamma)$ let $A_{ij}$ be projection onto functions of $Y_i,Y_j$ with both single-coordinate conditional means zero. Thus one takes a two-coordinate conditional mean, subtracts the two single-coordinate means and adds the overall mean. We claim that for $u=f-P$,
\begin{equation}\label{eq:anova}
        \sum_{i<j}\|A_{ij}u\|_{L^2(\gamma)}^2
                    \le C\|u\|_{L^2(g\gamma)}^2.
\end{equation}
Indeed, after removing any two entries, $S=N^{-1}\sum_{k\ne i,j} U_k$ is independent of them. With probability at least $1-\exp(-c e^a)$ it exceeds an absolute $c_2>0$. To see this truncate each $U_k$ to $Y_k\le a-1$. Its expectation is $\Phi(-1)$ and its bound is $e^{a^2/2-a}$. The elementary multiplicative Chernoff bound applies after division by this bound, using $e^{-x}\le1-(1-e^{-1})x$ for $0\le x\le1$. Also $\E S^{-2}\le N^2 e^{3a^2}$ by retaining one entry. By Cauchy--Schwarz,
$\E[S^{-1}\mathbf1_{\{S<c_2\}}]\le N^{-4}$ for large $a$.

For any sum $H=\sum H_{ij}$ of such pair functions, on $g\ge c_2$ use orthogonality. On $g<c_2$ use $H^2\le N^2\sum H_{ij}^2$ and condition separately on each pair, with $g\ge S$. This gives $\int H^2/g\dd\gamma\le C\sum\|H_{ij}\|^2$. Take $H_{ij}=A_{ij}u$ and apply Cauchy--Schwarz to $\int uH\dd\gamma$ to get \eqref{eq:anova}.

\paragraph{A high sum and a free contrast.}
Take opposite labels $+1,-1$ at $i,j$. In the independent standard normal coordinates
\[
       s=(Y_i+Y_j)/\sqrt2,\qquad t=(Y_i-Y_j)/\sqrt2
\]
the two-coordinate conditional mean of $f$ is
\begin{equation}\label{eq:pair}
       \E\frac{\sinh(ht)}{\cosh(ht)+R_s},\qquad
       R_s=\frac{\sum_{k\ne i,j}U_k}{2e^{hs-a^2/2}},
\end{equation}
by balance of the remaining signs. Put $l=\log(K(1+r))$ for a large fixed $K$ and restrict
\[
                   2h+l/h\le s\le 2h+(l+1)/h .
\]
Then $\E R_s\le 2 e^{-l}$. With probability at least $3/4$, $R_s\le 8e^{-l}$. The Gaussian mass of this interval is at least
\begin{equation}\label{eq:mass}
             c N^{-2} h^{-1}e^{-2l-(l+1)^2/(2h^2)} .
\end{equation}

\paragraph{Hermite coefficients in the contrast.}
For an odd integer $j'>n$ write $m=j'$ in this paragraph. For $R\ge0$ the coefficient of $H_m/\sqrt{m!}$ of $\sinh(ht)/(\cosh(ht)+R)$, multiplied by $(-1)^{(m-1)/2}$, is
\begin{equation}\label{eq:fourier}
 \frac{2}{h\sqrt{m!}}\int_0^\infty
 \frac{u^m e^{-u^2/2}}{\sinh(\pi u/h)}
 \begin{cases}
    \cosh(u\arccos(R)/h),&0\le R\le1,\\
    \cos(u\operatorname{arcosh}(R)/h),&R>1
 \end{cases}
 \dd u .
\end{equation}
For verification write $R=\cosh z$, using $z=i\arccos R$ in the first case. The function is the half sum of $\tanh((ht+z)/2)$ and $\tanh((ht-z)/2)$. Integration by parts once in the Hermite coefficient leaves a derivative against $H_{m-1}$. The Fourier transform of $(h/2)\sech^2(ht/2)$ is $(2\pi u/h)/\sinh(\pi u/h)$ by the substitution $w=e^{ht}$ and Euler's beta integral. Shifting the contours crosses no pole since $|\Im z|\le\pi/2$. The Gaussian transform of $H_{m-1}\phi$ then gives \eqref{eq:fourier}.

We spell out the size estimates. For $m\in(n,n+h\sqrt n]$, set $w_m(u)=u^m e^{-u^2/2}/\sqrt{m!}$. At $\sqrt m$ it has order $m^{-1/4}$ by Stirling. It stays comparable on $[\sqrt m,\sqrt m+1]$ and is at most $C m^{-1/4}e^{-(u-\sqrt m)^2/2}$ everywhere by the second derivative of its logarithm. On this short interval and $R\le8e^{-l}$ the first quotient in \eqref{eq:fourier} is at least $c e^{-\pi\sqrt m/(2h)}$ because $\arccos R\ge\pi/2-2R$. Elsewhere for $R\le1$ the integrand is nonnegative.

The absolute contribution with $R>1$ is at most
\[
                 C h^{-1}m^{-1/4}e^{-\pi\sqrt m/h}.
\]
Indeed for $u\ge h$ use $1/\sinh(\pi u/h)\le C e^{-\pi u/h}$ and integrate the Gaussian majorant. For $0<u<h$ use $h/(\pi u)$ and integrate $u^{m-1}/\sqrt{m!}$, exponentially small in $m$ since $\sqrt m/h$ is large. Each of the two subtracted single-coordinate means in $A_{ij} f$, at fixed $s$, obeys the same latter coefficient bound. Conditional on the remaining entries it is a constant plus a multiple of magnitude at most one of $\tanh((\pm ht+b')/2)$ for some real $b'$. Its derivative transform has the same modulus regardless of this real translation.

Thus for large $r$ the coefficient of $A_{ij}f$ has magnitude at least
$c h^{-1} m^{-1/4}e^{-\pi\sqrt m/(2h)}$ for every indicated odd $m$. The polynomial term $A_{ij}P$ has degree at most $n$ in $t$. Sum the squared coefficients over at least $c h\sqrt n$ odd indices, noting $\sqrt m/h\le r+1$. Integrate using \eqref{eq:mass} and then sum over $N^2/4$ pairs in \eqref{eq:anova}. This proves the theorem.
\end{proof}

\section{Combining the bounds}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:main}]\phantomsection\label{pr:main}
Theorem~\ref{th:small} with $a=D/\sqrt2$ gives the first implication since $\log a\sim\log D$ and $2c<c_0$ can be arranged. Section~\ref{sec:upper} gives the second and the upper bound in \eqref{eq:large}. For $D\ge D_0$ Theorem~\ref{th:pairs} gives the lower exponent since $\log(2+D)=o(\sqrt n/D)$ and $\log^2(2+r)=o(r)$.

For $2\le D\le D_0$ take $(x,t)=\pm(h,1)$ with $h=D/2$. Reflection gives the Bayes equalities for the uniform prior. Its density relative to $\gamma$ is at least $e^{-h^2/2}$ and the posterior mean is $\tanh(hy)$. This is \eqref{eq:fourier} at $R=0$. Summing the same block of odd coefficients gives at least $c_{D_0} e^{-\pi\sqrt n/h}$. This also proves the matching lower exponent for bounded $D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:acc}]\phantomsection\label{pr:acc}
Write $u=\log(1/\delta)$, $v=\log(2+D)$. Along sequences with $u/v\to\infty$, test the two degrees immediately outside a fixed relative neighbourhood of $D^2 u^2/(4\pi^2)$ in \eqref{eq:large}. Monotonicity gives the equivalent. If $u/v$ stays bounded and $D\to\infty$, the first implication in Theorem~\ref{th:main} gives the lower order. For the upper order take $n$ a sufficiently large constant times $D^2(u+v)^2$. Then $L\ge n/2$ and \eqref{eq:local} gives error at most $\delta$. On bounded ranges of $D,u$ the required degree is bounded and positive, since the binary experiment at $D=2$ has constant risk one and affine risk $1/2$. A subsequence argument proves uniform comparability.
\end{proof}

\section{Small diameters at arbitrary degrees}\label{sec:weak}

At small diameter the optimal order of differentiation can approach the degree itself. The resulting change in the exponent occurs at $D\sqrt n$ of constant order. Here the binary experiment does attain the leading logarithm throughout.

\begin{maintheorem}\label{th:weak}
Uniformly as $n\to\infty$ and $0<D\le2$, put
\[
 N=n+1,\qquad u=\frac{\pi}{D\sqrt N},\qquad
 z=\frac{2}{\sqrt{u^2+4}+u},\qquad \theta=uz=1-z^2 .
\]
For either worst excess, including the Hilbert space versions,
\[
                  \log E_n(D)\sim N(2\log z-\theta).
\]
Thus for $D\sqrt n\to\infty$ the leading term is $-2\pi\sqrt n/D$. For $D\sqrt n\to0$ it is $2N\log(D\sqrt N/\pi)$.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:weak}
Use Theorem~\ref{th:trans} with radius two, and set $M=n-m+1=N-O(\sqrt n\log n)$. Fix $0<b<\pi$. Use the full falling factorial in Section~\ref{sec:upper}. For every integer $0\le k\le M$ it gives
\[
      E_n(D)\le9 M_b^2(k!)^2(D/b)^{2k}\frac{(M-k)!}{M!}.
\]
Write $\Psi(M,b)=M(2\log z_b-\theta_b)$ with $z_b,\theta_b$ defined as in the theorem using $M,b$ in place of $N,\pi$. For $k=M t$ the logarithm of the factorial expression, up to $O(\log M)$ by Stirling, is
\[
        M\left[2t\log(tD\sqrt M/b)+(1-t)\log(1-t)-t\right].
\]
It is minimized at $t=\theta_b$, where it equals $\Psi(M,b)$. Round $k$ upwards. The derivative in $k$ beyond the minimum is
$2\log(t/\theta_b)+\log((1-\theta_b)/(1-t))$. Integrating over at most one unit costs $O_b(\log M)$ even at the upper endpoint, since $\theta_b\ge c_b/\sqrt M$ and the logarithmic singularity is integrable.

The derivatives of $\Psi$ with respect to $\log M$ and $\log b$ are $2M\log z_b$ and $-2M\theta_b$, respectively, by stationarity. Both have magnitude at most $2|\Psi|$ and $|\Psi|\ge c_b\sqrt M$. Thus replacing $M$ by $N$ changes the size by a factor tending uniformly to one. Letting $b\uparrow\pi$ proves the upper bound.

For the reverse inequality take the binary example from the proof of Theorem~\ref{th:main}. At the smallest odd $j>n$, formula \eqref{eq:fourier} gives the absolute coefficient
\[
      \frac{1}{h\sqrt{j!}}\int_0^\infty
                \frac{v^j e^{-v^2/2}}{\sinh(\pi v/D)}\dd v,\qquad h=D/2 .
\]
Set $v_0=z_\pi\sqrt j$ using $j$ in place of $N$. Retain $[v_0,v_0(1+1/j)]$ and use $1/\sinh x\ge2e^{-x}$. The exponent $j\log v-v^2/2-\pi v/D$ is maximal at $v_0$ and varies there by at most an absolute constant on this interval. The length divided by $h$ is at least $c/\sqrt j$ for all $D\le2$. Stirling shows that the log of the squared coefficient is at least $\Psi(j,\pi)-O(\log j)$. The mixture density relative to $\gamma$ is at least $e^{-1/2}$. Replace $j$ by $N$ as before.
\end{proof}

\section{Computing the full polynomial for one shifted reading}\label{sec:solver}

Consider $N\ge2$ alternatives with means $a e_i$ in $\R^N$. First use the vector target $e_i$. A dense implementation after removing the common coordinate has $N\binom{N-1+n}{n}$ coefficients. Permutation symmetry reduces the optimization to a problem whose size is bounded independently of $N$ at fixed degree.

\begin{maintheorem}\label{th:orbit}
Write $p_l(j)$ for the number of partitions of $j$ into at most $l$ positive parts, including the empty partition for zero. The full degree $n$ minimax estimator is obtained by a linear least squares problem in
\[
          \sum_{j=0}^n(n+1-j)p_{N-1}(j)
\]
unknowns. At fixed degree both the number of rows and the number of columns are constant for $N\ge n+2$. If the targets are vectors $t_i$ equidistant from $\bar t=N^{-1}\sum_i t_i$, apply the matrix with columns $t_i$ to this same rule. It is minimax, and its risk is the original risk times $\sum_i\|t_i-\bar t\|^2/(N-1)$. This last assertion also holds for the unrestricted rule.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:orbit}
The uniform Bayes rule for estimating $e_i$ is equivariant and has constant conditional risk by permutation symmetry, so is minimax. Its first component is invariant in the other $N-1$ coordinates. Write $h_k=H_k/\sqrt{k!}$ and let $S_\lambda^l$ be the sum of the distinct products of normalized Hermites in $l$ variables whose positive degrees form $\lambda$, divided by the square root of the number of products. Then
\[
           h_k(y_1)S_\lambda^{N-1}(y_2,\ldots,y_N),
                      \qquad k+|\lambda|\le n ,
\]
are an orthonormal basis under standard noise for that invariant subspace. For its coefficient vector $c$, form the translated coefficients $T_0 c$ when the first mean is shifted and $T_1 c$ when the second is shifted. The conditional vector loss is
\[
             \|T_0c-e_{\varnothing}\|^2+(N-1)\|T_1 c\|^2 ,
\]
where $e_{\varnothing}$ selects the constant. For $T_0$ translate $h_k$ in one variable. For $T_1$ split off the second coordinate using
\[
 S_\lambda^{N-1}=\sum_{j:m_j>0}\sqrt{m_j/(N-1)}\,
                   h_j(y_2)S_{\lambda\setminus j}^{N-2}.
\]
Here $m_j$ is the multiplicity including padded zeros and removal of a zero keeps the partition. The identity follows by counting products. Translate $h_j$ and collect rows by the first degree, translated second degree and remaining partition. At $N\ge n+2$ no partition-size restrictions remain. These are the two sparse matrices in the fit.

For the last assertion write $F$ for the fitted vector. Linearity of orthogonal projection gives $\sum F_i=1$ and the claimed rule is Bayes after applying the target matrix. Under state $i$ the second moment matrix of $F-e_i$ is invariant under permutations fixing $i$ and annihilates the all-ones vector. For centred labels its contraction against their Gram matrix thus depends only on $\|t_i-\bar t\|^2$ and the sum of squared centred norms, since centred labels sum to zero. Hence conditional losses coincide. The average error matrix commutes with all permutations and so equals the orthogonal projection off constants times the original risk divided by $N-1$. This gives the factor. The same reasoning applies to the posterior probabilities.
\end{proof}

\paragraph{A comparison with unrestricted risk.}
For the vector problem the posterior is the softmax of $aY$. If $U=e^{a Z_1}$ then the unrestricted risk is
\[
             1-e^{-a^2/2}\int_0^\infty
                   \E[U^2 e^{-v U}](\E e^{-vU})^{N-1}\dd v.
\]
Indeed average the squared posterior norm under the mixture by changing to standard noise and integrate the reciprocal of the sum of the $U_i$. We use Gaussian quadrature and adaptive integration in $\log v$. At $a=1.2$ the reported reference risks changed by less than $3\cdot10^{-12}$ between 160 and 256 nodes.

For comparison with fits on arbitrary lists, write the best affine rule as $A(y)=b+By$ in centred coordinates and $u_i=t_i-A(x_i)$. The signed residual $(t_i-A(y))e^{x_i\cdot y-\|x_i\|^2/2}$ has Hermite component of degree $j$ equal to the coefficient of $w^j$ in
\[
       (u_i-wBy+w^2 Bx_i)\exp(w x_i\cdot y-w^2\|x_i\|^2/2).
\]
This follows by averaging the residual at $wy+\sqrt{1-w^2}Z$ for $|w|<1$. The earlier compressed fit ties the coefficient on each alternative across all degrees. Independent weights at each degree give nested spaces containing every earlier fit through that degree before rank truncation. For the symmetric lists below we average each component uniformly across alternatives and allow a free multiple of the affine slope. This restriction suffices for the tied fit by permutation averaging. The entries are fractions of the risk decrease from affine to unrestricted, with $a=1.2$.

\begin{center}\small
\begin{tabular}{@{}rrcrrr@{}}
\toprule
$N$ & $n$ & Tied weights & By degree & Full polynomial & Unknowns in full fit\\
\midrule
$8$ &5& .72820& .90889& .98740&45\\
$64$ &3& .93792& .94019& .94026&14\\
$64$ &5& .94201& .98161& .99483&45\\
$64$ &9& .90643& .98427& .99988&284\\
$64$ &13& .90593& .98434& .999996&1263\\
$10^6$ &5& & & .99131&45\\
\bottomrule
\end{tabular}
\end{center}
At $N=64$ the affine and posterior risks are $0.962714$ and $0.942505$. At $N=10^6$ their difference is only $1.78\cdot10^{-6}$. The fit and risk calculation at this size require no $N$-vectors. Evaluation of a general vector answer still uses the readings and writes $N$ entries. The direct posterior is cheaper to evaluate. The full polynomial serves as a comparison for degree restrictions and for compression.

\begin{question}
For fixed $0<\delta<1$, does $n_\delta(D)/(D^2\log^2 D)$ converge as $D\to\infty$ to a constant independent of $\delta$? The negative half-line in Lemma~\ref{lem:cusp} and the harmonic progression in Theorem~\ref{th:trans} both give a logarithm. Their constants leave a gap in the transition.
\end{question}

\end{document}